\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,graphicx,verbatim}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{15586A}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Adam Guetz},pdftitle={In Several Places at Once: A Primer on Quantum Clone Radial Shells}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\abs}[1]{\left\lVert#1\right\rVert}
\graphicspath{{figures/}}
\pdftrailerid{}
\newtheoremstyle{plainer}{6pt}{4pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{plainer}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\title{In Several Places at Once\\[6pt]\large A primer on quantum clone radial shells (QCRS)}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{\nolinkurl{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 25, 2026}
\begin{document}
\maketitle
\begin{abstract}
\noindent Quantum clone radial shells (QCRS) draws relations in which things play different roles. It turns a table of such relations into a shape. An entity gets one copy, a \emph{clone}, for every role it plays. Its clones attract one another, and each is pulled toward a set distance from the entity it plays a role in. Left alone, the clones of an entity would merge into one point. The shells work against that, and the balance is the layout. What is left of the pull and of the errors in distance is the \emph{tension}. It shows where the layout does not fit the relations. This primer gives the rules and works through small examples: a tetrahedron, a bipyramid with two resting shapes, relations that cannot fit in three dimensions, and a link that becomes an entity. Then it takes a detour through more dimensions to find better layouts, and shows why this can work: in enough dimensions, every local minimum is a best layout. On a map of 55 papers, 41 are linked into one group. When random starts went straight up to eight dimensions and were then turned and pressed flat, the distances within this group typically differed by $0.3\%$ of a link's length between two of them. Clones in the same role on one entity also repel. On eleven networks we asked how often two linked entities are closer than two without a link. A very weak repulsion raised this share from between $43\%$ and $86\%$ to between $66\%$ and $93\%$. A stronger one changed little, except where the links leave the entities little freedom.
\end{abstract}

\section{The idea}

Two kinds of drawings led to this model. In a \emph{force-directed} layout, linked things pull on each other like springs. In a \emph{radial} layout, things sit on rings around a center. Both are made for links between two things. Many relations are richer. When a van visits a well, the van and the well play different roles in the visit, and the visit has a date and a crew of its own. Drawn as a line from van to well, it loses these details. Drawn as a point between them, it keeps the details, but the van and the well are no longer linked directly, and the whole picture changes shape.

QCRS grew out of the wish to draw such relations with the means of both. It does not look for the one right place of a thing. It gives the thing a copy for every role it plays, puts each copy on a shell around the thing it relates to, and draws the copies together. That is what the name says: quantum clone radial shells. The word \emph{quantum} is a picture and nothing more. An entity is in several places at once, as a particle can be in a superposition of places. No quantum mechanics is used.

\section{The rules}

The input is a table. Each line says that one entity, the \emph{player}, plays a role in another, the \emph{stage}:
\begin{center}\small
\begin{tabular}{lll}\toprule player & plays the role & in the stage\\\midrule
visit 1 & visit to & well 7\\
visit 1 & trip of & van 3\\
visit 2 & visit to & well 7\\
visit 2 & trip of & van 5\\
well 7 & well on & pad 2\\\bottomrule
\end{tabular}\end{center}
Every entity can appear on both sides. Well 7 is a stage for visits, and it plays a role on its pad. A database is already in this form. The row that holds a key is the player, the row that the key points to is the stage, and the column is the role. Many rows can point to the same one.

Each line is a \emph{link}. It becomes one point, a \textbf{clone} of its player. For the clone $i$ of player $p$ on the stage $s$, write $x_i\in\R^3$ for its position and $w_i>0$ for its weight. The \textbf{center} of an entity is the weighted mean of its own clones,
\begin{equation}\label{center}
c_p=\frac{\sum_{i\text{ a clone of }p}w_i\,x_i}{\sum_{i\text{ a clone of }p}w_i}.
\end{equation}
An entity that plays no role anywhere has no clones. Its center is a free point.

The center has two jobs. It attracts the entity's own clones, and it carries the shells on which the clones of \emph{other} entities sit when they play roles in this one. Three rules act on the clones (Figure~\ref{rules}).

\begin{itemize}\setlength{\itemsep}{2pt}
\item \textbf{Pull.} A clone is drawn to the center of the entity it is a copy of.
\item \textbf{Shell.} A clone is drawn to distance $R$ from the center of its stage, from inside and from outside.
\item \textbf{Push.} Clones on the same shell, meaning the same stage and the same role, repel.
\end{itemize}

\begin{figure}[h]\centering\includegraphics[width=.92\linewidth]{rules}
\caption{The three rules. Left: with no shells, the clones of $A$ would merge. Middle: $A$ plays a role in $S$ and in $T$, which are too far apart for its two clones to meet, so the pull and the shells hold each other in tension. Right: clones in the same role on $S$ push apart.}\label{rules}\end{figure}

There is \textbf{one radius} $R$ for all roles unless we choose otherwise. A different radius for one role is a dial, used in Section~\ref{dials}. Clones in different roles on the same stage do not repel, even though their shells then have the same size.

As an energy, with pull strength $k$, shell stiffness $g$ and repulsion $b$,
\begin{equation}\label{energy}
E(x)=\frac k2\sum_i w_i\abs{x_i-c_{p(i)}}^2+\frac g2\sum_i\bigl(\abs{x_i-c_{s(i)}}-R\bigr)^2+b\sum_{\text{same shell}}\frac1{\abs{x_i-x_j}} .
\end{equation}
The last sum has each pair of clones on one shell once, and is left out when $b=0$. (Our code replaces $1/d$ by $1/\sqrt{d^2+0.01}$, so that the push stays finite.) The clones and the free centers move, and the other centers follow from \eqref{center}. The layout is where the motion comes to rest. The examples use $k=1$, $R=1$, and stiff shells, $g=20$. The repulsion is on at the start and fades to zero, unless stated otherwise, so that it steers the layout without bending the final shape.

Appendix~\ref{code} has a short version of the model in about thirty lines of code.

\section{Tension}\label{tension}

With no shells, the pull wins and the clones of each entity merge. With no pull, it costs nothing when the clones of an entity lie far apart. The interesting case is both at once, and the first question is whether both can be satisfied.

We call the pull and shell energy left at rest the \textbf{tension}. It is zero exactly when all clones of each entity meet at one point \emph{and} every clone is at distance $R$ from the center of its stage. The clones then sit on their own centers, so the question is about centers alone:
\begin{quote}
\emph{There is a layout without tension exactly when the centers can be placed so that every linked pair is $R$ apart.}
\end{quote}
When the relations ask for distances that cannot all hold at once, some tension has to remain. A layout can also have tension for another reason. It may be stuck although a better one exists, or a push that stays on may keep it from fitting.

\paragraph{The tetrahedron.} Take four entities, every pair joined by one link. Four points with all distances equal form a regular tetrahedron. From 100 random starts, the layout came to rest in that shape 100 times, with zero tension.

\paragraph{Five entities, all linked.} Five points in $\R^3$ cannot all be the same distance apart, so tension has to remain (Figure~\ref{shapes}, right). In four dimensions they can, and it vanishes. Table~\ref{dims} shows the pattern: $n$ mutually linked entities need $n-1$ dimensions. So the \emph{lowest} tension says something about the relations, namely how well they fit in the space provided. On a line it can be computed. The pull and the shell of a link act like two springs in a row, so the link costs at least $\frac{10}{21}(d-1)^2$, where $d$ is the distance between the centers of its two entities. The sum over all links is least when the centers stand in equal steps of $2/n$.

\begin{table}[h]\centering\small
\begin{tabular}{rrrrrr}\toprule
entities, all linked & 1D & 2D & 3D & 4D & 5D\\\midrule
3 & 0.317 & 0 & 0 & 0 & 0\\
4 & 0.952 & 0.163 & 0 & 0 & 0\\
5 & 1.905 & 0.503 & 0.156 & 0 & 0\\
6 & 3.175 & 1.021 & 0.327 & 0.144 & 0\\\bottomrule
\end{tabular}
\caption{Lowest tension, with each pair linked in both directions. On a line it is $10(n-1)(n-2)/63$ for $n$ entities, which 40 random starts found for three and four entities, but not for five and six. The other values are the lowest found in 40 starts.}\label{dims}\end{table}

\begin{figure}[t]\centering\includegraphics[width=\linewidth]{shapes}
\caption{Layouts at rest. The first three are free of tension, so each entity's clones lie on its center. In the last, each pair is linked in both directions, and the clones (orange) are pulled off their centers. Lighter lines lie behind.}\label{shapes}\end{figure}

\paragraph{Where the tension sits.} The \textbf{clone spread} of an entity is the root mean square distance of its clones from its center, weighted as in \eqref{center}. It is zero when the entity has found one place that suits all its roles, and large when its relations pull it in different directions. So it shows which entities pay for the tension.

\section{One set of links, two shapes}\label{two}

Add a fifth entity to the tetrahedron, linked to three of the four. The expected shape is a triangular bipyramid: two tetrahedra that share a face. There is a second answer. The fifth corner is at distance $R$ from three corners of a triangle, and only two points in space are: one on each side. One gives the open bipyramid. The other is where the fourth corner already is, so the bipyramid folds shut and two entities share a spot. Every link still has length $R$, so both shapes have zero tension, and pull and shells cannot tell them apart.

The push can. The two tips both play a role in the same corner, so their clones share a shell and repel. How strongly they do so at the start decides how often the shape opens (Figure~\ref{repulsion}). The octahedron behaves the same way and needs a stronger push. The direction of the links matters here. If the three corners played roles in one of the tips instead, the clones of the two tips would not share a shell, and the push would not keep the tips apart.

\begin{figure}[h]\centering\includegraphics[width=.58\linewidth]{repulsion}
\caption{How often the open shape is found, by the repulsion at the start. The repulsion then fades to zero. All runs came to rest with zero tension.}\label{repulsion}\end{figure}

\paragraph{Folding is common.} Let all links have the same radius, and suppose the entities can be colored with four colors so that linked entities always differ in color. Put each color at one corner of a regular tetrahedron of side $R$. Every link then has length $R$, and the layout has no tension, however many entities there are. So zero tension does not mean that different entities are in different places.

Take a map of 55 of our own papers, which serves as an example from here on. Links join 88 pairs among 52 of them: one paper builds on another, cites it, or shares an idea with it. Four colors are enough, so in principle all 52 could rest on four points. In practice random starts do not fold that far. Each run has 1{,}238 pairs of papers without a link. In 24 runs with no repulsion, 72 such pairs in all shared a spot, meaning that they ended closer than $0.05R$. In 24 runs with $b=0.3$ at the start, 33 did. But the push acts only between clones that share a stage \emph{and} a role. Two papers that use nothing in common are never pushed apart.

\paragraph{A type is a shared relation.} Any two papers do have something in common: they are both papers. The table can say so. Let every paper play the role \emph{type} in one entity that stands for the type. All papers then have a clone on one shell, and the push acts between any two of them. This needs no new rule.

A type link should be weak, since it says little about any one paper. On our map it has weight $0.1$, and the links between papers have weights from $0.3$ to $2$. Its shell has radius $2.5R$, by the dial of the next section, so that all 55 papers have room. The repulsion stays on at $b=0.05$, weakened to $12b/n$ on a shell with $n>12$ clones. (The program for this map, which we also use for the networks in Table~\ref{shrink}, gives every entity one more clone, of weight $0.02$, with radius zero around its own center. This clone can move. It counts in the weighted mean and is drawn toward it. In two resting layouts of the map we took these clones out again, and no distance changed by as much as $0.0001R$.) Over 24 runs, a total of 24 pairs without a link ended closer than $0.3R$. Without the type links the total was 160. The price is a hollow map. Every paper is drawn to the same distance from one center, so almost all of them settle near one sphere.

\section{The dials}\label{dials}

\paragraph{A radius for a role.} Let the three links to the top of the tetrahedron be a different role, with its own radius $\rho$, and keep $R=1$ on the base. The layout is a pyramid with sides $\rho$. It is free of tension as long as the top can reach all three base corners, that is, for $\rho\ge1/\sqrt3\approx0.577$. Below that the top lies flat in the base and is under tension: at $\rho=0.5$ its distance to the corners is $0.576$, not $0.5$. A role radius is a claim about distance, and tension appears when such claims conflict.

\paragraph{Weights and strengths.} A heavier clone counts for more in its entity's center and is pulled harder. Raising the pull relative to the shells favors compact entities over exact radii. A layout that is free of tension stays free of tension whatever the weights and strengths. Strengths decide who gives way in a conflict, and radii decide the shape.

\paragraph{Attributes.} A date or a size concerns only the entity itself. It can be a link from the entity to itself, with radius $0$. Its clone is drawn to the center and counts in the mean, so the center gives way less to each of the other clones. A layout without tension stays without tension when the new clone is put on the center.

With the dials a reader says what matters for the question at hand, so one table can have many pictures.

\section{Turning a link into an entity}\label{reify}

A link can become an entity of its own. This is called \emph{reification}, and it is useful when a link has details. ``Van 3 visited well 7'' could be a single link. In the table of Section~2 it is an entity instead, visit 1, which has room for a date and a crew. In general, the link ``$A$ plays a role in $S$'' is replaced by a new entity $L$ to which both $A$ and $S$ are linked. Undoing it restores the link.

The geometry changes, because the direct link aimed at the distance $R$ between $A$ and $S$. Now each only aims at its own distance from $L$, and the angle at $L$ is free. Without tension, and in two or more dimensions, two links of radius $R$ allow any distance from $0$ to $2R$. Two links of radius $R/2$ allow any distance from $0$ to $R$. Reifying loosens the link.

One way to keep the distance uses repulsion. Let $A$ and $S$ play the \emph{same} role in $L$, with radius $R/2$. Their clones then share a shell and repel, which favors opposite sides of $L$. If they are still opposite when the push has faded and there is no tension, their distance is $R$. We reified all six links of the tetrahedron and ran 60 starts for each choice (Figure~\ref{reified}). The shared role gave back the regular tetrahedron in all 60, and the other two choices never did. The price is that the two ends look alike, so the direction of the link has to be recorded as an attribute.

\begin{figure}[h]\centering\includegraphics[width=.66\linewidth]{reify}
\caption{Distances found between formerly linked corners after reifying all six links of the tetrahedron.}\label{reified}\end{figure}

\paragraph{Keeping the energy.} Another way needs no repulsion and keeps the direction. Let $L$ take over the role of $A$ in $S$, with radius $R_2$, and let $A$ play a role in $L$, with radius $R_1$ and its old weight. All other links stay as they are, nothing else is attached to $L$, and there is no repulsion. Then the best position of $L$ can be solved for (Proposition~\ref{bars}). What remains, in two or more dimensions, is a shell for the clone of $A$ around $S$ that costs nothing at any distance between $|R_1-R_2|$ and $R_1+R_2$, and outside that range has stiffness $g$ if both new shells have stiffness $2g$. Three choices stand out:
\begin{itemize}\setlength{\itemsep}{2pt}
\item \emph{Bar}, $R_1=0$ and $R_2=R$. The range is the single distance $R$. The energy is unchanged for every layout, in every dimension. The best place for $L$ is halfway between the clone of $A$ and the nearest point of its old shell.
\item \emph{Cable}, $R_1=R_2=R/2$. The range is $0$ to $R$. The link can pull but not push. A resting layout is kept if the link is stretched there, and can relax if it is compressed.
\item \emph{Strut}, $R_1=\tfrac32R$ and $R_2=\tfrac12R$. The range is $R$ to $2R$. The link pushes below $R$, does nothing within the range, and pulls only beyond $2R$. A resting layout is kept if the link is compressed there.
\end{itemize}
A resting layout with tension always contains compressed links, since otherwise shrinking the whole layout would lower its energy. So turning \emph{every} link into a cable removes all tension. We checked these statements on five entities all linked to each other and on three random graphs with 8 entities and 23 links. As bars, all links together changed the resting energy by less than $10^{-11}$.

\section{Centers and the graph Laplacian}\label{lap}

If the shells are held exactly, a clone of $p$ on $s$ sits at $c_s+Ru_i$, where $u_i$ is a unit vector. Averaging over the clones of $p$ as in \eqref{center} and collecting terms gives
\begin{equation}\label{laplace}
\sum_{i\text{ a clone of }p}w_i\,\bigl(c_{p}-c_{s(i)}\bigr)=R\sum_{i\text{ a clone of }p}w_i\,u_i .
\end{equation}
The left side compares each center with the centers of its stages. This is the weighted graph Laplacian of the relation ``plays a role in'', applied to the centers. So once the directions of the clones are known, the centers solve a linear equation. The hard part is the directions, which depend on the centers in turn. A QCRS layout is a state in which the two agree.

\paragraph{A start from eigenvectors.} The Laplacian also suggests where to begin. Count each link in both directions, which makes the Laplacian symmetric. Take three orthonormal eigenvectors with the smallest nonzero eigenvalues, or as many as there are, and use them as the coordinates of the centers. This is the classical spectral drawing of a graph \cite{Hall,Koren}. Then scale it so that a typical link has length $R$, and put each clone on its shell, facing its own center. (If the two centers coincide, any direction will do.)

For some relations this start is already the answer. Suppose that every link can be carried to every other link by a symmetry of the graph, and that the smallest nonzero eigenvalue occurs exactly three times. The symmetries then act on the three coordinates by rotations and reflections, so all links have the same length, and scaling makes that length $R$. The layout is free of tension before anything has moved. The graphs of the five regular solids are of this kind (see \cite{Winter} for the wider subject). For the cube, the icosahedron and the dodecahedron, none of 20 random starts found the regular solid.

Elsewhere it is only a start. On the map of our papers it came to rest lower than 21 of 24 random starts. On four random graphs, each with 14 entities and 44 links, it did worse than the typical random start on three and better than every random start on the fourth.

\section{Dimensional annealing}\label{anneal}

A layout at rest need not be a good one. Take a sheet of 24 triangles, with its 19 corners as entities and its 42 edges as links in both directions, and fold it flat onto one triangle. Every link has length $R$, folded or open, so neither layout has tension. But the open sheet is the better one. It is a hexagon, so the straight line between two corners lies on it. In any other layout without tension the triangles keep their shape, and this line becomes a path of the same length. So no such layout puts two corners farther apart. Whichever corners repel, none of these layouts has less repulsion than the open sheet.

Give every clone of the folded sheet a small random kick (normal, with standard deviation $0.1R$ along every axis), let it settle with a little repulsion ($b=0.05$), and let the repulsion fade to zero (Figure~\ref{sheetfig} and Table~\ref{sheettab}).
\begin{itemize}\setlength{\itemsep}{1pt}
\item In the plane it never opened in these runs. To turn a triangle over, its corners would have to pass through a line, and the shells are too stiff for a small kick to do that.
\item In space it opened sometimes, and less often the larger the sheet. Otherwise it came to rest in another fold.
\item With a fourth dimension it opened every time.
\end{itemize}
The directions of the links matter for this, because clones repel only around their stage. We also ran 100 kicks in four dimensions with a single link on every edge. When the directions were random, the sheet of 24 triangles never opened, and a sheet of 6 triangles opened 25 times. When the links ran around every triangle, both sheets opened every time.

\begin{figure}[t]\centering\small
\begin{minipage}{\linewidth}
One kick, through four dimensions\\[1pt]
\includegraphics[width=\linewidth]{sheet1}\\[5pt]
Twenty kicks in space: 5 sheets open\\[1pt]
\includegraphics[width=\linewidth]{sheet2}\\[5pt]
The same twenty kicks, with a fourth dimension: 20 sheets open\\[1pt]
\includegraphics[width=\linewidth]{sheet3}
\end{minipage}
\caption{A folded sheet of 24 triangles. The paper is light in front and blue on its back. In the first row, yellow and purple show how far a corner reaches into the fourth dimension. At \url{https://learnedresponselabs.github.io/explainers/one-circle-unfolded/} you can fold and open a related kind of sheet by hand, whose panels all fit one circle.}\label{sheetfig}\end{figure}

\begin{table}[h]\centering\small
\begin{tabular}{rrrrrr}\toprule
triangles & corners & edges & in the plane & in space & in four dimensions\\\midrule
6 & 7 & 12 & 0\% & 55\% & 100\%\\
24 & 19 & 42 & 0\% & 21\% & 100\%\\
54 & 37 & 90 & 0\% & 9\% & 100\%\\
96 & 61 & 156 & 0\% & 2\% & 100\%\\\bottomrule
\end{tabular}
\caption{How often a folded sheet ended open after a small kick, with a link in both directions on every edge. There were 400 kicks for each size in space, and 100 in the plane and in four dimensions. The odds in space depend on the way the clones move. Here all motion stops whenever it goes uphill. With a friction of $0.5$ or $2$ times the speed instead, the smallest sheet opened $55\%$ and $57\%$ of the time and the next one $18\%$ and $20\%$. With a friction of only $0.05$ these were $84\%$ and $64\%$.}\label{sheettab}\end{table}

\paragraph{Why four dimensions are enough.} Put the folded sheet in one plane and the open sheet in another, at right angles to the first. Then turn from one to the other. If a corner is at $y$ in the fold and at $x$ on the open sheet, at angle $s$ it is at $(\cos s\,y,\ \sin s\,x)$. All links keep the length $R$, because they have it at both ends. Every other distance grows or stays the same, because it is at least as large on the open sheet. So repulsion never has to climb. Up to a rotation at each moment, this motion is due to Alexander \cite{Alexander}; see also Bezdek and Connelly \cite{BC}. In twice the dimension it leads from any layout without tension to any other one in which no two entities are closer. The folded bipyramid needs only one more dimension. Its two outer corners swing along a circle until they are opposite (Figure~\ref{annealfig}, left).

This gives a general procedure:
\begin{enumerate}\setlength{\itemsep}{1pt}
\item \textbf{Open.} Add one or more dimensions, with a small random kick into them.
\item \textbf{Settle} there.
\item \textbf{Press.} Charge every point an energy $\frac q2z^2$ for its extra coordinate $z$, and raise $q$, the \emph{pressure}, slowly until the layout is flat. With several extra dimensions, first turn the layout so that its thinnest directions are the ones to be pressed, and press them all together.
\end{enumerate}

The path alone is not enough, because something has to push the layout along it. We took 100 folded layouts each of the bipyramid and the octahedron. With $b=0.05$, a small kick within three dimensions opened 3 of the bipyramids and no octahedron, and the same kick through four dimensions opened all of them. Without repulsion none opened.

\begin{figure}[h]\centering\includegraphics[width=.86\linewidth]{annealing}
\caption{Left: the two outer corners of a folded bipyramid, seen in the plane at right angles to the triangle they share. In 3D they can only be at the top or the bottom of the circle. With a fourth dimension they swing apart along it until they are opposite. The shape is then flat in another direction, and that one is pressed away. Right: the map of our papers. Each dot is one of 24 starts, and the number is their average. The kick moves each coordinate by up to $0.3R$. The two reddish detours press the axes that were opened, and the dark ones turn the layout first. In all of them the pressure rose over the same total time. The last row starts in eight dimensions instead of coming to rest in three first.}\label{annealfig}\end{figure}

\paragraph{On the map of papers.} This map has the type links of Section~\ref{two}, and its repulsion stays on, so no resting layout is free of tension. There are many such layouts: 24 random starts came to rest at 22 different energies, on average $0.34$ above the lowest we have found. A kick of up to $0.3R$ within three dimensions brought 23 of the 24 back to where they were. A kick of up to $R$ lowered 18 of them and raised 6, and the average fell to $0.26$.

More dimensions removed these traps. When the 24 layouts settled in more dimensions, the gap between the highest and the lowest energy shrank from $0.59$ in three to $0.15$ in four, $0.01$ in five and less than $0.001$ in eight. In eight dimensions they all became nearly the same layout. The reason is that the energy is a convex function of the squared distances, and in enough dimensions the possible squared distances form a convex set. The proof asks for far more dimensions than eight (Section~\ref{proved}).

\paragraph{The way down.} The squared distances possible in three dimensions do not form a convex set, so it matters how the layout is pressed flat. Turning a layout changes no distance and costs no energy, so we are free to choose which directions to press. We compared the choices from the same 24 layouts. The pressure always rose over the same total time, 750 units in all (Figure~\ref{annealfig}, right). Pressing the new axes away one at a time gained nothing from more dimensions in this time: the average was $0.13$ above the lowest through four dimensions and $0.15$ through eight. Turning the layout first and then pressing its thinnest directions together did gain. The average fell from $0.10$ through four dimensions to $0.07$ through five, $0.04$ through six and $0.03$ through eight. The two steps did best together. In eight dimensions, turning alone gave $0.08$, and pressing together alone gave $0.12$.

\paragraph{Straight from a random start.} There is no need to come to rest in three dimensions first. We opened the same 24 random starts at once to eight dimensions, let them settle briefly, and turned and pressed them as before. They ended $0.007$ above the lowest on average, and 21 of them within $0.01$. This took about $13{,}100$ steps, fewer than the $15{,}700$ it took to come to rest in three dimensions, though a step in eight dimensions costs more.

\paragraph{How much the start matters.} Links join 41 of the 55 papers into one group, with 820 distances between them. Take the layouts from two different starts, and the median change of these distances. The median of that number over all pairs of starts was $0.4R$ after coming to rest in three dimensions, and $0.003R$ after going straight through eight.

In all, we sent the 24 starts through eight dimensions in four ways: from rest in three dimensions or straight from the start, and pressing for the full time or only until the layout was flat. Of these 96 runs, 64 ended within $0.01$ of the lowest energy found. We compared each of the 64 with the best one, and marked a paper when the median change of its distances to the other 40 was more than $0.1R$. Only six papers were ever marked, always in the same three pairs. So a small part of a layout may still have a second place to rest, as the bipyramid does.

We repeated the experiment with separate code, which comes to rest at every pressure, from 12 random starts of its own. Turned and pressed together from eight dimensions, all 12 ended within $0.002$ of the lowest energy found, on average $0.0006$ above it. The distances between the 41 papers differed by $0.001R$ from start to start, measured in the same way. With one axis at a time the average was $0.009$, and through four dimensions it was $0.03$. So with enough time, more dimensions helped even without turning. A third program has a fixed friction of $0.5$ and no extra clones, and it ran for a fixed time in the model. A detour got 150 units to settle, 750 to be pressed, and up to 1{,}000 to come to rest in three dimensions. The runs without a detour got up to 1{,}500. For the detours this was not enough. When the pressing began, the energies in eight dimensions were still up to $0.25$ apart, and at rest they differ by less than $0.001$. On average the final energies were higher, too. Over 24 random starts, turning and pressing together from eight dimensions had the lowest average, $0.20$ above the lowest energy found. Three dimensions alone gave $0.37$. Compared start by start, the gain is $0.17\pm0.03$ (mean and standard error). One axis at a time from eight dimensions gave $0.26$, but that difference, $0.06\pm0.03$, could be chance: it was absent in the last twelve starts, which we added after the first twelve. So a detour may need more time to settle and to be pressed than these runs gave it. We did not vary the two times separately.

\paragraph{Between whole dimensions.} While a layout is being pressed, its dimension need not be a whole number. For each point, count the pressed directions in which it is still more than $R/20$ away from the flat space. Average this over all points and add three. On the way down from eight dimensions, the map passed $7$ at a pressure of about $q=0.003$, $5$ at $0.03$, $3.5$ at $0.06$ and $3.05$ at $0.09$ (medians of twelve starts). So almost all of the flattening happened in this range, which suggests where to press slowly.

The first versions of QCRS used such in-between dimensions on purpose. They shrank the extra coordinates with a Huber or $L^1$ cost. For a point that is far out, such a cost grows like the distance and not like its square, so that some clones were already flat while others still used the extra room. Table~\ref{shrink} compares two costs of this kind with the squares used above, on this map and on five other networks. Both are Huber costs: they grow like the square up to $R/10$ and linearly beyond. The first is charged for the distance of each point from the flat space. The second is charged for each pressed direction, on the root mean square of all points along it, times the number of points. It is close to an $L^1$ cost on the directions. With it, every fifth step also turns the layout a little, toward its principal directions.

Every start went straight up to eight dimensions and was turned once before the pressing. The pace of each cost was set so that the three took roughly the same number of steps: the force at distance $R$ grew by a factor $e$ in $225$, $330$ and $480$ units of time.

\begin{table}[h]\centering\small
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
 & & & tension & \multicolumn{4}{c}{energy above the lowest found}\\\cmidrule(l){5-8}
 & & & & & & Huber, & Huber,\\[-1pt]
 & entities & links & in 3D & 3D only & squares & by point & by direction\\\midrule
map of papers & 56 & 274 & $1.11$ & $0.302$ & $0.004$ & $0.062$ & $0.008$\\
small world & 123 & 243 & $0.25$ & $0.305$ & $0.047$ & $0.065$ & $0.063$\\
preferential attachment & 128 & 253 & $0.20$ & $0.234$ & $0.033$ & $0.051$ & $0.028$\\
three-way relations & 129 & 192 & $0.14$ & $0.093$ & $0.025$ & $0.024$ & $0.023$\\
question, object, technique & 70 & 138 & $0.09$ & $0.067$ & $0.055$ & $0.051$ & $0.060$\\
tree & 128 & 127 & $0.00$ & $0.000$ & $0.000$ & $0.000$ & $0.000$\\\bottomrule
\end{tabular}
\caption{Averages over twelve random starts on each network. The last three columns went through eight dimensions. The map has 55 papers and their type. The fifth network is a table of 46 papers with three keys. The other four are made up.}\label{shrink}\end{table}

\paragraph{Where it helps less.} The detour gained more on networks with more tension in three dimensions. A tree has almost none, and its four averages agree to the precision shown. The table of questions, objects and techniques nearly fits in three dimensions. There the squares ended $0.012\pm0.012$ below the runs that stayed in three dimensions (mean and standard error over the twelve starts), which could be chance. The kind of cost mattered less than the detour itself. The three ended close together on most networks. On the map of papers, though, the Huber cost by point did worse than both others from all twelve starts. These runs compare three complete schedules, so they do not single out the effect of the cost.

On the four random graphs of Section~\ref{lap}, with no repulsion, four dimensions led to lower tension in 36 of 156 cases and to higher tension in 14. The kick in three dimensions gave 12 and 0. The detour is a second look, not a guarantee, so keep the better of the two layouts.

\section{How much the push matters}\label{pushsec}

Many force-directed layouts use one power of the distance for the attraction and a lower one for the repulsion. A stronger push then only makes every resting layout larger \cite{BBK}. Here the radius $R$ sets the size, so the strength $b$ can change the shape. This section asks how much it does. Unless we say that it fades, the push now stays on until the layout is at rest.

\paragraph{Why a weak push can be enough.} Links set distances, and usually they leave much open. The 243 links of the small world in Table~\ref{shrink} set 243 distances. Its 123 entities have 369 coordinates, and six of these only move or turn the whole. So 120 directions remain, about one for each entity, in which the links decide nothing. (At random places this number depends only on which pairs are linked \cite{AR}.) Without a push, chance decides there. A push has a preference, however weak it is. As it gets weaker, the lowest layout approaches the layouts that repel least among all those with the least tension (Proposition~\ref{weak}). This suggests a large step from no push to a weak one, and little change after that. It does not prove it. The proposition speaks only of the lowest layouts, in the limit of a vanishing push, and our runs come to rest in local minima.

\paragraph{Eleven networks.} We tried this on the six networks of Table~\ref{shrink}, on the map of papers without its type links, and on four versions of a made-up list of 77 visits by vans to wells \cite{Table}. In the first version every visit names its well, pad, operator, van and yard. In the others the yard, the operator and the pad move, one after the other, to the rows that determine them. Each network was laid out from six random starts without a push, and at ten strengths from a thousandth of our usual $b=0.05$ to a hundred times as much.

Can the links be read from such a layout? We compare a pair of linked entities with a pair that has no link. How often is the linked pair the closer one? By chance it would be half of the time. (In the prediction of links this share is known as the AUC. Ties count one half. Type links and types are left out. Entities in separate parts count as a pair without a link, although nothing fixes how these parts lie.) Figure~\ref{pushfig} has the answer. Without a push the share lies between $43\%$ and $86\%$. These layouts are folded onto themselves. In the small world, for example, $42\%$ of the pairs without a link are closer than $R$. A thousandth of the usual push leaves $13\%$. On every network this very weak push raises the share, to between $66\%$ and $93\%$. From there to a hundred times the usual strength it moves by at most 11 points, with one exception.

\begin{figure}[h]\centering\includegraphics[width=.97\linewidth]{push}
\caption{Left: how often a linked pair of entities is closer than a pair without a link, for eleven networks and pushes of different strength. Each point is the median of six random starts. The thick line is the map of papers with its type links. Right: what this share gains from a thousandth of the usual push to the usual one, against the number of directions that the links leave open. A thin line joins a network to the same one with type links added. The hollow dots are networks with random links and no types.}\label{pushfig}\end{figure}

\paragraph{When the strength matters.} The exception is the map of papers with its type links. There the share is $84\%$ at a thousandth of the usual strength and $97\%$ at the usual one. Are the type links the reason? We gave the entities of each of the other ten networks one common type, with weight $0.1$ and radius $2.5R$ as on the map. Now the same step raised the share on nine of the ten, by 6 to 30 points. Without the type links it had changed it by less than 4.

The right part of Figure~\ref{pushfig} suggests why. A link closes at most one direction, and now every entity has one link more. In the small world, the type links close all 120 that were open. When nothing is open, a layout can in general only move if links change their length. So a push has to work against the links, and for that it needs strength. (A layout that is folded onto itself can have more freedom than the count says. When two opposite corners of an octahedron meet, for example, the shape can still bend.) Crowding alone does not explain it. The tree has about as many entities around its type, but it had 251 open directions and keeps 126, and there the strength still did not matter.

Is it the freedom, or something else about types? To find out, we made twelve networks without types. Each has 120 entities in one part and between 119 and 420 random links, all with the same role (the hollow dots in the figure). With about one direction or more open for each entity, the same step changed the share by less than 1 point. With about half a direction it gained 2 to 3 points, and with almost none 11 to 16.

More links also mean more clones that repel. To keep the two apart, we gave every link of the six networks with at most 240 links both directions. That closes no direction, but more pairs of clones repel, in the two largest of these networks more than in any of the twelve. Now the step gained 2 to 3 points in these two, and changed the share by less than 1 point in the other four. So crowding has a part in the effect, but a small one. The two networks with 420 links in one direction have fewer such pairs and almost no open directions, and there the gain was 15 to 16 points. As long as no link repeats what others fix, the open directions per entity are nearly three minus the linked pairs per entity. This gives a quick estimate, but it also means that these runs cannot tell the two apart. In practice a low count is the warning sign, and the table shows it before anything is drawn.

Small stiff shapes are an extreme case. The links of a bipyramid or an octahedron leave nothing open. A fold in such a shape is a trap, and a weak push does not open it. We followed a folded bipyramid and a folded octahedron while the push grew in steps of $0.01$, and after each step let the push fade on a copy. The push held the folded corners apart. But when it faded the shape folded shut again, for the bipyramid up to $b=0.10$ and for the octahedron up to $b=0.34$, until two corners without a link were within $0.05R$ of each other. One step later the shape stayed open. From random starts, with a push that stayed on until the layout was at rest and then faded, $b=0.05$ gave the open shape in 57 of 100 cases for the bipyramid and in 15 for the octahedron. With $b=0.4$ it was all 100 for both.

\paragraph{The start matters more than the strength.} Take two layouts of one network, and the median change of the distances between entities that are joined by a chain of links. Between two random starts at the usual strength, this change was typically between $0.22R$ and $1.00R$, depending on the network. When the push on one layout was turned up to ten times its strength in two steps, the change was between $0.01R$ and $0.26R$, and on every network it was smaller than between two starts. When the push was turned off instead, in six steps, the share of Figure~\ref{pushfig} changed by less than 2 points on ten of the networks, and their tension fell below $10^{-9}$. On the map of papers it fell from $97\%$ to $89\%$, and tension remained. There, turning the push off changed the distances by $0.51R$, more than the $0.46R$ between two starts. On the other ten networks it changed them by less than two starts did. The map has eight groups of four papers that are all linked to each other, and no point is $2.5R$ away from all four corners of a regular tetrahedron with sides $R$.

How the points come to rest matters, too. The layouts above come from a standard minimizer. When the points moved with friction instead, for a fixed time and from other random starts, the share at the usual strength was nearly the same on five of the eleven networks and lower on the other six. On the tree it was $79\%$ instead of $94\%$. The pattern was the same: a tenth of the usual push raised the share on every network, and from there to ten times the usual strength it moved by less than 8 points.

\paragraph{Which clones repel matters more, too.} Entities of one type repel each other. At the usual strength, the added type links raised the share on all ten networks, and most where it had been low: from $63\%$ to $90\%$ for the table of questions, objects and techniques, and from $66\%$ to $91\%$ for the one list of visits. A push a hundred times as strong had only brought $69\%$ and $72\%$ there. The price is tension, which became at least four times as large. The type links also need the push. At a thousandth of its usual strength they lowered the share on seven of the ten networks, in the small world from $87\%$ to $60\%$. We also let all clones of different entities repel, as if on one large shell, which is not a rule of the model. That raised the share even more, to $92\%$ or above on every network.

\paragraph{In practice.} Keep a weak push on, or turn it off slowly at the end, and look at several starts before trying several strengths. There is no advantage in a very weak push, and with type links it is too weak. If the links leave little open, as in a small table, begin with a strong push and let it fade. Compare tension, clone spread and energy between layouts with the same push. A stronger one raises the energy, and the tension of the lowest layout cannot fall. What counts is $b/(kR^3)$: making all radii twice as large divides it by eight. (This is exact if the softening of the push grows with the radii.)

\section{What can be proved}\label{proved}

Appendix~\ref{proofs} has the exact statements and the proofs. In words:

\begin{itemize}\setlength{\itemsep}{2pt}
\item \textbf{Enough dimensions remove every trap} (Theorem~\ref{traps}). With one dimension fewer than there are points to place, or more, any layout that is a local minimum has the lowest energy there is.
\item \textbf{Low pressure means a good layout} (Proposition~\ref{press}). Pressing back down can still end in a poor layout. But the pressure it takes to keep a layout flat limits how far its energy can be above the lowest.
\item \textbf{Twice the dimension always has a way down} (Proposition~\ref{double}). Between any two layouts at rest there is a path on which the energy goes straight from one value to the other. So a better layout can be reached without ever climbing.
\item \textbf{A flat picture has to choose} (Proposition~\ref{equals}). In enough dimensions the problem is convex, and a convex problem that treats equal entities equally has solutions that do the same. Take five papers that all cite one paper and have no other links, and let the push stay on. In the lowest layout over all dimensions, their clones are all equally far apart. They stay so if the quadratic cost of Section~\ref{anneal} is charged in all directions. Five points cannot do that in three dimensions, where some have to become neighbors and others not. So something is always decided on the way down.
\item \textbf{Without a cycle there is no conflict} (Theorem~\ref{floor}). No shell can cost less than it would on its own. If the links form no cycle, all shells reach this cost at once, and the clones of every entity meet.
\item \textbf{A weak push breaks ties} (Proposition~\ref{weak}). As the push gets weaker, the tension of the lowest layout falls to the least there is. In the limit, this layout has the least repulsion among all layouts with that tension.
\end{itemize}

\section{Reading a layout}

\begin{itemize}\setlength{\itemsep}{2pt}
\item \textbf{Links have a length, other pairs do not.} Two linked entities want to be $R$ apart, so a link that is much longer or shorter is a sign of tension. The distance between two entities without a link is determined only as far as chains of links determine it. After a detour through eight dimensions, the distances within the largest linked group of our map came out nearly the same from most starts, but the separate groups lay differently around one another each time. So compare several layouts before reading a distance off a picture.
\item \textbf{Being in the same place can mean little.} Two entities with nothing in common can land on one spot by chance.
\item \textbf{Tension is about distances, not about meaning.} It shows where this layout does not give the links their lengths. Another layout may fit better, and a push that stays on can prevent a fit by itself. Even where nothing fits, this does not say that one of the relations is wrong.
\end{itemize}

\section{Related methods}

Each ingredient has a history. Laying out a graph by springs and repulsion goes back to Eades \cite{Eades} and to Fruchterman and Reingold \cite{FR}. Asking for given distances between points is the approach of Kamada and Kawai \cite{KK} and of stress majorization \cite{GKN}. Whether links of fixed length determine a shape is the subject of rigidity theory \cite{AR}. The number of open directions in Section~\ref{pushsec} is its count of degrees of freedom, and the bipyramid of Section~\ref{two} is a standard kind of example: it cannot flex, yet it has two shapes. Holding distances by moving points directly back onto their constraint is common in computer animation \cite{PBD}.

Giving an entity several copies is not new either. Eades and de~Mendon\c ca \cite{EM} split a vertex into copies until every link can have its ideal length, but do not pull the copies together again. Epasto and Perozzi \cite{EP} give a node one copy for each cluster among its neighbors, with a term that ties every copy to the original. For tables, homogeneity analysis puts each row at the center of its categories \cite{MdL}. For facts with a named relation, a knowledge graph embedding can let the second entity lie on a sphere around a point given by the first and the relation \cite{XHZ}. The closest relative in method is \emph{divide and concur} \cite{GE}. It gives each variable one replica per constraint, and works with two operations: satisfy each constraint on its own replicas, and replace the replicas of a variable by their average. (Derbinsky and others \cite{DBEY} derive it from a known method of convex optimization and give the replicas weights.) Clones are replicas, shells are the constraints, and the center is the average. In QCRS forces take the place of these two steps, clones in the same role also repel, and the same entity can be a variable in one relation and a constraint in another. We found no earlier work that puts these parts together.

Passing through extra dimensions also has a history. Purisima and Scheraga \cite{PS} looked for low-energy shapes of molecules by starting in a high dimension and lowering it step by step. Van Schaik and others \cite{SBTG} moved molecules in four dimensions to fit them to measured distances between atoms. For one molecule this worked from seven of nine starting structures, against three in space. Pickard \cite{Pickard} gives atoms extra dimensions and takes them away with a growing quadratic cost, as we do. One of the tests is a flat sheet of $207$ carbon atoms with prescribed bonds. With one extra dimension, the low-energy sheet with the prescribed connectivity and topology came out about sixty times as often as with none. De~Leeuw \cite{DeLeeuwP} does the same for least-squares scaling, where a distance is given for every pair of points. The method starts from the best layout in full dimension and follows it while a growing quadratic cost presses the unwanted dimensions flat. This can still end in a layout that is not the best, as the paper notes. In graph drawing, Gajer, Goodrich and Kobourov \cite{GGK} lay out large graphs in a higher dimension and project the result down. Jhun, Son, Choi and Lee \cite{JSCL} also use the name \emph{dimensional annealing}, for maps of networks in the hyperbolic plane: one extra direction lets nodes pass each other, and a growing $L^1$ cost presses it flat.

The push does the work of the entropy term in the maxent-stress model of Gansner, Hu and North \cite{GHN}. There, distances are given for some pairs only. A weak repulsion between the other pairs, reduced step by step, settles what these distances leave open. In maps of neighbors such as t-SNE, the balance of attraction and repulsion changes the picture a great deal \cite{BBK}.

The proofs use known ideas too. For plain graphs without repulsion, the convexity behind Theorem~\ref{traps}, and the fact that every local minimum in full dimension is a best one, are due to De~Leeuw, under the name full-dimensional scaling \cite{DeLeeuw,DeLeeuwP}. The later paper also has the condition of Proposition~\ref{press} for a flat layout to stay a local minimum. The step from flat local minima to global ones is familiar from low-rank semidefinite programming \cite{BM,JBAS}, and the matrix $S$ in the appendix is the stress matrix of the theory of tensegrities \cite{Connelly}. The words bar, cable and strut come from there as well. That a second term which fades to zero picks one of many equally good solutions (Proposition~\ref{weak}) is a familiar principle in optimization \cite{Attouch}.

We have not compared QCRS with other layout methods on a common task, and do not claim that its pictures are better than theirs.

\section{Try it}

A short set of tests catches most mistakes in a new version of the model:
\begin{enumerate}\setlength{\itemsep}{1pt}
\item With no shells, every entity's clones merge.
\item Three and four mutually linked entities give an equilateral triangle and a regular tetrahedron, with zero tension.
\item Five mutually linked entities keep some tension in three dimensions and none in four. With links in both directions it is $0.156$ in three.
\item The bipyramid sometimes folds without repulsion. With $b=0.4$ at the start it opened in all our runs.
\item In our runs, reifying the links of the tetrahedron with one shared role of radius $R/2$ gave back their lengths once the push had faded.
\item In our runs, a folded bipyramid opened when it passed through four dimensions with a little repulsion. After a small kick, a folded sheet of triangles, with a link in both directions on every edge, stayed folded in the plane and opened every time in four dimensions.
\item The eigenvector start gives a regular octahedron with zero tension before anything moves.
\end{enumerate}
The code of the experiments, the networks and the stored results come with this paper.

\section*{A note on process}\addcontentsline{toc}{section}{A note on process}
{\small
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program. The QCRS model itself, with its clones, shells and dimensional annealing, is the author's.

The numerical experiments illustrate the statements and enter no proof.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\appendix
\section{Statements and proofs}\label{proofs}

\paragraph{Setting.} Let $D\ge1$, and let the table have at least one link. Let $y_1,\dots,y_N$ be all the points that can move: the clones, and the centers of entities without clones. Weights, radii and repulsion may differ from link to link and from shell to shell, as long as $k$, $g$, $w_i$ and $R_i$ are positive and $b\ge0$. Two clones on a shell with $b=0$ have no term in the energy and may be in the same place. Two clones that repel are always apart, since the energy would be infinite otherwise. We leave out attributes, whose radius is $0$, and assume that no entity has just one clone and has it on its own shell, since that length would be zero in every layout.

Put the points in the rows of an $N\times D$ matrix $Y$ and let $G=YY\T$. Every length in \eqref{energy} is $\abs{\sum_jv_jy_j}$ for a fixed vector $v$ whose entries sum to $0$. Its square is $q=v\T Gv$, which is linear in $G$. In terms of $q$ the three kinds of terms are
\[
\tfrac12kw\,q,\qquad \tfrac12g\,(q-2R\sqrt q+R^2),\qquad b\,q^{-1/2}.
\]
All three are convex, because $-\sqrt q$ and $q^{-1/2}$ are. \emph{So the energy is a convex function of $G$}, and the dimension enters only through the condition that $G$ has rank at most $D$. (The same holds if $1/d$ is softened to $1/\sqrt{d^2+0.01}$, as in our code.)

Write the energy as $\sum_\alpha\varphi_\alpha(q_\alpha)$ and let $S=\sum_\alpha\varphi_\alpha'(q_\alpha)\,v_\alpha v_\alpha\T$. In this \emph{stress matrix} a stretched link counts positively, and a compressed link or a repulsion negatively. It is defined as long as no clone sits at the center of its stage. The gradient of $E$ in $Y$ is $2SY$, so a layout is \emph{at rest} when $S$ is defined and $SY=0$. The vector of ones is also sent to $0$.

At bounded energy every connected part of the table is bounded, so in each dimension some layout has the lowest energy. Any $N$ points lie in $N-1$ dimensions. So the lowest energy over all dimensions exists, and it is reached in $\R^{N-1}$.

\begin{theorem}[No traps]\label{traps}
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] A layout at rest has the lowest energy of all layouts in all dimensions exactly when $S$ is positive semidefinite.
\item[(b)] If $D\ge N-1$, every local minimum has the lowest energy of all layouts in all dimensions. The same holds in any $\R^D$ for a local minimum whose points all lie in a proper affine subspace.
\item[(c)] All layouts that are lowest over all dimensions agree on the distance from each clone to its stage, on the total pull, and on the distance between any two clones that repel.
\end{enumerate}
\end{theorem}
\begin{proof}
No clone sits at the center of its stage at a local minimum. Suppose some do. Move the points by $\varepsilon Z$, with $Z$ chosen so that these zero lengths all change. Each of those terms falls by $gR\,\varepsilon$ times a positive number, for $Z$ and for $-Z$ alike. The other terms change to first order by opposite amounts for $Z$ and $-Z$, so one of the two lowers $E$. Hence $S$ is defined at a local minimum, and $SY=0$ there.

(a) Let $S$ be positive semidefinite. For any other layout with matrix $G'$, convexity gives $E(G')\ge E(G)+\tr S(G'-G)=E(G)+\tr SG'\ge E(G)$, since $\tr SG=\tr Y\T SY=0$. Conversely, let $u\T Su<0$. Give every point $j$ one more coordinate, $tu_j$. Then $G$ becomes $G+t^2uu\T$ and the energy changes by $t^2\,u\T Su+O(t^4)$, which is negative for small $t$.

(b) If the points lie in a proper affine subspace, the extra coordinate in (a) can use a direction of $\R^D$ that is still free. A local minimum therefore has $u\T Su\ge0$ for every $u$, and (a) applies. Otherwise $Y$, measured from the mean of its rows, has rank $D\ge N-1$, hence $N-1$. Its columns and the vector of ones span $\R^N$, and $S$ sends all of them to $0$. So $S=0$, and (a) applies again.

(c) At the midpoint of two lowest matrices $G$ the energy is no higher. The shell and repulsion terms are strictly convex in $q$, so it would be lower if any of those lengths differed. What is left of the energy is the pull, so it agrees too.
\end{proof}

\begin{proposition}[Pressure]\label{press}
Let a layout in $\R^D$ be at rest, and let $-\mu_0$ be the lowest eigenvalue of $S$. (So $\mu_0\ge0$, because $S$ sends the vector of ones to $0$.) Its energy is at most
\[
\mu_0\,\sum_j\abs{z_j}^2
\]
above the lowest in any dimension, where the $z_j$ are the points of a best layout, measured from their mean. Now let the points leave $\R^D$ as well, at a cost of $\mu$ times the squared distance they go. A local minimum in $\R^D$ is still a local minimum if $\mu>\mu_0$, and is no longer one if $\mu<\mu_0$.
\end{proposition}
\begin{proof}
Let $G'$ be the matrix of the best layout. As in Theorem~\ref{traps}(a), $E(G')\ge E(G)+\tr SG'\ge E(G)-\mu_0\tr G'$. For the second claim, take a layout $X'$ in $\R^D$ near the given one, with stress matrix $S'$, and add extra coordinates $U$. By convexity the total is at least $E(X')+\tr U\T(S'+\mu I)U$. If $\mu>\mu_0$ and $X'$ is close enough, the last term is not negative, and $E(X')$ is at least the energy we started from. If $\mu<\mu_0$, lift the points along the eigenvector for $-\mu_0$, as in the proof of Theorem~\ref{traps}(a).
\end{proof}

In Section~\ref{anneal} the cost is $\frac q2$ times the squared distance, so $\mu=q/2$. Suppose that a flat layout is a local minimum of the energy together with this cost, with an extra direction open to it. Then $\mu\ge\mu_0$, so its energy is at most $\mu\sum\abs{z_j}^2$ above the lowest. This is a reason why pressing slowly helps, and not a full explanation. That a layout has gone flat in a run does not show that it is a local minimum, and the bound is usually far above the true gap.

\begin{proposition}[Twice the dimension]\label{double}
Let $X$ and $X'$ be two layouts in $\R^D$, with points $x_j$ and $x_j'$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] For $0\le t\le1$ put the point $j$ at $(\sqrt{1-t}\,x_j,\ \sqrt t\,x_j')$ in $\R^{2D}$. This path leads from $X$ to $X'$. On it every squared distance goes straight from its old value $q$ to its new value $q'$: at the time $t$ it is $(1-t)q+tq'$. The energy at that time is at most $(1-t)E(X)+tE(X')$.
\item[(b)] If both layouts are at rest, the layout can also be blown up on the way, by a factor that is $1$ at both ends, so that its energy is exactly $(1-t)E(X)+tE(X')$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) If $v$ and $v'$ are the difference of two points in $X$ and in $X'$, their squared distance on the way is $(1-t)\abs v^2+t\abs{v'}^2$. Centers are points or weighted means of points, so they move by the same formula. The energy is a convex function of the squared distances, so it is a convex function of $t$.

(b) At rest no clone sits at the center of its stage, so none does on the way. Blowing up a layout by $\sqrt\lambda$ multiplies all squared distances by $\lambda$. Let $F(t,\lambda)$ be the energy at time $t$ after this. As a function of $\lambda$ it is strictly convex, because of the shells. It tends to infinity, and does so uniformly in $t$, because the length from a clone to its stage stays above some positive number on the way. By (a), $F(t,1)$ is at most $m(t)=(1-t)E(X)+tE(X')$. Let $\lambda(t)\ge1$ be the largest $\lambda$ with $F(t,\lambda)\le m(t)$. There $F(t,\lambda(t))=m(t)$.

These factors are bounded. To see that they are continuous, let $t_n\to t$, and let $\lambda^*\ge1$ be a limit point of the $\lambda(t_n)$. Then $F(t,\lambda^*)=m(t)$, so $\lambda^*\le\lambda(t)$. If $1<\lambda<\lambda(t)$, strict convexity gives $F(t,\lambda)<m(t)$. The same then holds at $t_n$ for large $n$, so $\lambda(t_n)>\lambda$. Hence $\lambda^*=\lambda(t)$.

The energy of a layout at rest does not change to first order when the layout is scaled. So it is lowest at $\lambda=1$, and $\lambda(t)=1$ at both ends.
\end{proof}

\begin{proposition}[Equals stay equal]\label{equals}
Let $n\ge2$ players each have exactly one clone on some shell, whose stage is not one of them, and let these clones repel. Let the players be interchangeable: exchanging any two of them leaves the table as it is, with its weights, radii and repulsion. Add to the energy a finite convex function of $G$ that does not change either when they are exchanged, such as $\mu\tr G$ with the points measured from their mean. Then in every layout that is lowest over all dimensions, their clones on this shell form a regular simplex, which takes $n-1$ dimensions.
\end{proposition}
\begin{proof}
An exchange keeps the shell, because its stage is not one of the players. It turns a lowest matrix $G$ into another lowest one. Their midpoint shows, as in the proof of Theorem~\ref{traps}(c), that the two agree on the distance between any two clones that repel. Exchanges can turn any pair of the $n$ clones into any other pair, so all their distances are equal. They are not zero, because the repulsion $b/d$ is infinite there.
\end{proof}

\begin{theorem}[Floor]\label{floor}
For every shell, take the lowest shell energy plus repulsion that its clones could have in $\R^D$ if there were nothing else. The energy of a layout in $\R^D$ is at least the sum of these numbers. It is equal exactly when every shell is at its own lowest energy and all clones sit at their own centers. Draw every link as an edge between its player and its stage. If these edges form no cycle, some layout reaches the sum. (A link from an entity to itself counts as a cycle, and so do two links between the same two entities.)
\end{theorem}
\begin{proof}
$E$ is the pull, which is at least $0$, plus one part for each shell, which is at least that shell's lowest energy. For the last claim, treat each connected part of the table by itself, start at one entity, and work outwards. Each new shell is attached to what is already placed at a single entity, its stage or one of its players. So it can be put in its best shape and moved rigidly until that entity is where it has to be. Every player gets all its clones at one point.
\end{proof}

\begin{proposition}[Bars, cables and struts]\label{bars}
Leave out the repulsion, and let the clone $x$ of $p$ be at distance $d$ from the center $c$ of its stage $s$. Replace this link by a new entity $L$ that takes the place of $p$ on the shell of $s$, with radius $R_2$, and in which $p$ plays a role with radius $R_1\ge0$ and the weight of the old link. Let both new shells have stiffness $2g$, let nothing else be attached to $L$, and leave all other links as they are. In two or more dimensions, the least cost of the two new shells over all positions of $L$ is $\frac g2\delta^2$, where $\delta$ is the distance of $d$ from the interval between $|R_1-R_2|$ and $R_1+R_2$. For $R_1=0$ this also holds on a line. Hence:
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] With $R_1=0$ and $R_2=R$ every layout keeps its energy.
\item[(b)] A layout at rest with positive tension has a link with $d<R$. Replace every link with $R_1=R_2=R/2$, in two or more dimensions, and let the energy of a layout be its energy with all new entities at their best positions. Then every layout at rest has zero tension.
\end{enumerate}
\end{proposition}
\begin{proof}
$L$ has a single clone, so its center is that clone, at some point $z$, and there is no new pull. With $\alpha=\abs{z-c}$ and $\beta=\abs{x-z}$ the cost is $g(\alpha-R_2)^2+g(\beta-R_1)^2$. In two or more dimensions $\alpha$ and $\beta$ can be any numbers with $|\alpha-\beta|\le d\le\alpha+\beta$. If $d$ is in the interval, $\alpha=R_2$ and $\beta=R_1$ cost nothing. If $d=R_1+R_2+\delta$, the best choice has $\alpha+\beta=d$ and shares the excess equally, which costs $2g(\delta/2)^2$. If $d=|R_1-R_2|-\delta$, the best choice has $|\alpha-\beta|=d$, and again shares the difference equally. When $R_1=0$, only the last two cases and $d=R_2$ occur, and there $z$ is on a line that contains $c$ and $x$.

(a) The interval is the single number $R$, so the cost is $\frac g2(d-R)^2$, as before.

(b) Scale a layout by $\lambda$ about any point. At $\lambda=1$ the energy changes at the rate of twice the pull plus $g\sum(d-R)d$, and this is zero at rest. If no link has $d<R$, every part is at least $0$, so all are $0$ and there is no tension. After the replacement a link costs $\frac g2(d-R)^2$ for $d>R$ and nothing otherwise, so the sum has only links with $d>R$, and this is always the case.
\end{proof}

\begin{proposition}[A weak push breaks ties]\label{weak}
Fix the dimension. Write the energy as $T+\beta P$, where $T$ is the tension, $P$ is the repulsion at some fixed strengths, and $\beta>0$ turns all of these strengths up or down together. For every $\beta$ let $Y_\beta$ be a layout with the lowest energy in this dimension.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] If $\beta<\beta'$, then $T(Y_\beta)\le T(Y_{\beta'})$ and $P(Y_\beta)\ge P(Y_{\beta'})$.
\item[(b)] Let $T_0$ be the least tension of all layouts, and $P_0$ the least repulsion $P$ among the layouts with tension $T_0$. If $P_0$ is finite, then
\[
0\le T(Y_\beta)-T_0\le\beta\,\bigl(P_0-P(Y_\beta)\bigr),
\]
and $P(Y_\beta)\to P_0$ as $\beta\to0$. So the extra tension is small even compared with $\beta$. (If $P_0$ is infinite, $T(Y_\beta)\to T_0$ still holds.)
\item[(c)] Let $\beta\to0$ along a sequence for which the layouts $Y_\beta$ converge, if necessary after each connected part of the table has been moved by itself. If $P_0$ is finite, the limit has tension $T_0$ and repulsion $P_0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Each of the two layouts is the lowest at its own strength, so
\[
T(Y_\beta)+\beta P(Y_\beta)\le T(Y_{\beta'})+\beta P(Y_{\beta'}),\qquad T(Y_{\beta'})+\beta'P(Y_{\beta'})\le T(Y_\beta)+\beta'P(Y_\beta).
\]
The sum of the two is $(\beta'-\beta)\bigl(P(Y_{\beta'})-P(Y_\beta)\bigr)\le0$, so $P(Y_{\beta'})\le P(Y_\beta)$. Now the first inequality gives $T(Y_\beta)\le T(Y_{\beta'})$.

(b), (c) Two clones that repel share a stage, so they are in the same connected part of the table. Moving a whole part therefore changes neither $T$ nor $P$. At bounded tension each part is bounded, so after such moves all layouts considered here stay in a bounded region. $T$ is continuous, and so is $P$ if the value $\infty$ is allowed. Hence some layout $Z$ has $T(Z)=T_0$ and $P(Z)=P_0$. Comparing $Y_\beta$ with $Z$ gives $T(Y_\beta)+\beta P(Y_\beta)\le T_0+\beta P_0$. Since $T(Y_\beta)\ge T_0$, this is the inequality in (b), and it shows that $P(Y_\beta)\le P_0$ and $T(Y_\beta)\to T_0$. A limit as in (c) then has tension $T_0$ and repulsion at most $P_0$, hence exactly $P_0$. Every sequence with $\beta\to0$ has a subsequence as in (c), so $P(Y_\beta)\to P_0$. If $P_0$ is infinite, compare $Y_\beta$ with a layout of finite repulsion whose tension is as close to $T_0$ as one likes.
\end{proof}

\section{The model in code}\label{code}

This is a short version, with equal weights, one radius, and a push that is softened and fades. It takes a list of at least one link and runs for a fixed time, without a test that the layout has come to rest. The tension it returns leaves out the push. The centers are linear in the points, so each kind of force needs one matrix and its transpose. For example, this call gives an equilateral triangle:
\begin{center}\small
\verb|layout([("A", "link", "B"), ("B", "link", "C"), ("C", "link", "A")])|
\end{center}

{\footnotesize\setlength{\parskip}{0pt}\begin{verbatim}
import numpy as np

def layout(links, dim=3, R=1., k=1., g=20., b=.3, time=300., seed=0):
    """links: a list of (player, role, stage).
    Returns the names, their centers, the clones (one for each link) and the tension."""
    names = sorted({n for p, _, s in links for n in (p, s)})
    P = np.array([names.index(p) for p, _, _ in links])
    S = np.array([names.index(s) for _, _, s in links])
    M, N = len(links), len(names)
    free = [i for i in range(N) if i not in P]       # no clones: the center is a free point
    C = np.zeros((N, M + len(free)))                 # centers = C @ points
    for i in range(N):
        C[i, :M] = (P == i) / max(1, (P == i).sum())
    C[free, range(M, M + len(free))] = 1
    I = np.eye(M, M + len(free))
    pull, shell = I - C[P], I - C[S]                 # clone minus own center, minus its stage
    same = np.array([[i != j and a[1:] == c[1:] for j, c in enumerate(links)]
                     for i, a in enumerate(links)], float)
    x = np.random.default_rng(seed).normal(size=(M + len(free), dim))
    v = np.zeros_like(x)
    h = .7 / np.sqrt(k * np.linalg.norm(pull, 2)**2 + g * np.linalg.norm(shell, 2)**2 + 60 * b)
    for t in np.arange(0, time, h):
        out = shell @ x
        far = np.linalg.norm(out, axis=1, keepdims=True) + 1e-9
        force = -k * pull.T @ (pull @ x) - g * shell.T @ (out * (1 - R / far))
        push = b * max(0, 1 - 3 * t / time)          # fades to zero after a third of the time
        d = x[:M, None] - x[None, :M]
        force[:M] += push * (d * (same / ((d**2).sum(-1) + .01)**1.5)[..., None]).sum(1)
        v = np.exp(-h) * (v + h * force)
        x = x + h * v
    far = np.linalg.norm(shell @ x, axis=1)
    return names, C @ x, x[:M], k/2 * ((pull @ x)**2).sum() + g/2 * ((far - R)**2).sum()
\end{verbatim}
}

\medskip\noindent{\small Version 2: Section~\ref{pushsec} and Proposition~\ref{weak} are new, and two values in Table~\ref{dims} are corrected.\par}

\end{document}